\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,64,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Nonvanishing of unframed rigid secondary classes of foliations},
 pdfauthor={Nuutti Kuosa},
 pdfkeywords={foliation, rigid secondary class, Haefliger structure, Bott connection, weighted circle action}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\F}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\dd}{\mathrm d}
\newcommand{\G}{\Gamma}
\title{\vspace{-2em}\bfseries\LARGE Nonvanishing of unframed rigid\\[3pt]
secondary classes of foliations}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small 27 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We construct smooth foliations of closed manifolds with nonzero
rigid secondary classes defined without a normal framing.
In codimension five a weighted circle action gives a foliation
on a closed $29$-manifold with $y_3c_2^2$ nonzero in degree thirteen.
In every codimension $q\ge7$ we detect a family of independent
classes, including at least $2^{\lfloor(q-5)/2\rfloor}-1$ in the
kernel of passage to the framed Weil algebra, counted across
degrees. The weighted foliations preserve a transverse volume
and have no compact leaves.
A separate construction in codimension ten uses the Poincar\'e
line bundle on a pair of dual tori. These examples disprove
the general vanishing assertion in Hurder's Problem F.5.6
of the 1992 list and Problem 12.4 of his later list.
\end{abstract}

\section{Introduction}
Can a secondary class that lifts through one stabilization of
the Weil algebra be nonzero on a foliation with no normal
framing specified? In codimension five we obtain
\[
  \Delta_{\F}(y_3c_2^2)\ne 0\quad\text{in }H^{13}(M;\R).
\]
Here the cocycle lifts to $WO_6$ since its differential before
truncation is $c_3c_2^2$, of polynomial weight seven.
The construction retains a flat rank-three quotient of the
normal bundle. On its kernel, an oriented plane, we need the
square of the first Pontryagin class to have nonzero product
with the odd form of the quotient. A circle action of
weights one and two supplies this product.

More precisely, Hurder's problems in \cite[F.5.6, p.~12 online]{Langevin}
and \cite[p.~19, Problem 12.4]{Hurder} concern the secondary part of
\[
 H^*(WO_{q+1})\longrightarrow H^*(WO_q)
       \xrightarrow{\Delta} H^*(B\Gamma_q;\R).
\]
We work throughout with real cohomology. The symbol $B\Gamma_q$ denotes the
classifying space for Haefliger structures of codimension
$q$, with no chosen normal framing. The map between the
Weil algebras truncates the polynomial part and drops the
generators of index $q+1$. We use $c_j(F)$ for the coefficient of $\zeta^j$
in $\det(I+\zeta F)$, with $F$ the curvature matrix, and $s_j(F)=\tr F^j$.
Thus $c_2$ on an oriented real plane represents $(2\pi)^2p_1$.
For odd $i$ we use $\dd y_i=c_i$. The weight of $c_j$ is $j$,
its degree is $2j$, and the degree of $y_i$ is $2i-1$.
In $WO_q$ polynomial weights above $q$ are discarded.
For the characteristic homomorphisms and the two different
stabilization maps see \cite[\S11, pp.~17--18]{Hurder},
\cite[\S6]{Classifying} and \cite[\S3]{Rigid}.
Write $r$ for the map on Weil cohomology and $\sigma$ for
stabilization of Haefliger structures by a transverse line.
Adding a trivial line with its flat connection gives
$\Delta_q r=\sigma^*\Delta_{q+1}$. Thus our classes also belong
to Hurder's $\mathcal R_q=\operatorname{im}\sigma^*$
\cite[(1) and Theorem 1.3]{Rigid}. The question concerns the secondary
part in degrees above $2q$ \cite[p.~16]{Classifying}.
The full composite preserves the unit
and may detect primary classes. Our tests have positive exterior
degree and total degree above $2q$, where all primary
polynomials vanish by Bott's theorem.

Morita \cite[Remark 7.6(iv), p.~716]{Morita} cites the first
1977 note of Fuchs \cite{Fuks1}. He reports a nonvanishing
announcement for the classes of Bott--Haefliger and
Bernstein--Rosenfeld, explicitly including the rigid classes.
The second note \cite{Fuks2} concerns variation. In the longer
account, Fuks \cite[pp.~253, 262, 270--271]{Fuks3}
distinguishes the relative theory from the framed one.
His Theorem 5.7 asserts injectivity for the framed
characteristic map. It uses Theorem 5.6, for which he
gives a sketch \cite[pp.~179, 267--270]{Fuks3}.

Hurder \cite[pp.~16--17]{Classifying} discusses the status of
this argument and records the lack of known examples for
the unframed rigid secondary classes at that time. His later
discussion \cite[p.~2, after Theorem 1.3]{Rigid} lists only
Pontryagin classes as known nonzero elements of $\mathcal R_q$.
In the framed examples of \cite[Propositions 3.5 and 3.6]{Rigid}
the underlying unframed structure is pulled back from a base
of dimension at most $2q$, so it cannot detect the degrees
considered here. We give a direct geometric proof of
injectivity on the span in Theorem~\ref{main}. The full
injectivity question in \cite[Conjecture 6.5]{Classifying}
is considerably stronger.

\begin{theorem}\label{main}
Put $q=n+2$, where $n=3$ or $n\ge5$. There is a smooth transversely oriented
codimension-$q$ foliation on a closed oriented manifold
whose characteristic map detects the following classes
linearly independently in the range
\begin{equation}\label{range}
 y_I c_2^k,\quad
 \varnothing\ne I\subseteq\{3,5,\dots\}\cap[3,n],\quad
 n+4-\min I\le 2k\le n+1.
\end{equation}
Here $y_I$ denotes the product in increasing order.
The foliation admits a smooth invariant transverse volume
and has no compact leaf.
\end{theorem}

Each monomial is already closed in $WO_{q+1}$ since
$i+2k\ge q+2$ for every $i\in I$. Its restriction is the displayed monomial.
The ideal generated by the odd $c_j$ contains every coboundary,
whereas the polynomial parts in \eqref{range} contain only $c_2$.
Thus the displayed monomials are independent in $H^*(WO_q)$
already before evaluation. The range contains $(I,2k)=(\{3\},4)$ for $q=5$. For $n\ge5$
it contains $I=\{5\}$ and the largest even integer at most $n$.
The same evaluations give universal nonvanishing for
$C^2$ structures. Indeed, let $c_{\mathcal F}$ classify the
smooth foliation and let $j:B\Gamma_q^\infty\to B\Gamma_q^2$
forget smoothness. The composite $jc_{\mathcal F}$ classifies
the same atlas in regularity two. By
\cite[Theorem 6.4, p.~16]{Classifying},
\[
 c_{\mathcal F}^{*}j^{*}\Delta^2(\xi)
   =\Delta_{\mathcal F}(\xi)
   =c_{\mathcal F}^{*}\Delta^\infty(\xi).
\]
No injectivity of $j^*$ is required. The examples also give
the assertion on the transversely oriented classifying space.

\begin{corollary}\label{ker}
For each $q\ge7$ the characteristic map detects at least
$2^{\lfloor(q-5)/2\rfloor}-1$ independent rigid classes in
$\ker(H^*(WO_q)\to H^*(W_q))$, where $W_q$ is the framed
Weil algebra.
\end{corollary}
\begin{proof}
Take $2k$ largest even with $2k\le n+1$ and let $I$ run over
the nonempty subsets of the odd integers from $5$ to $n$.
Then $\min I+2k\ge q+3$. In $W_q$ we have $\dd y_2=c_2$ and
\[
 \dd(y_2y_Ic_2^{k-1})=y_Ic_2^k,
\]
since all other terms have polynomial weight at least
$\min I+2k-2>q$. There are $\lfloor(q-5)/2\rfloor$
available indices. Apply Theorem~\ref{main}.
\end{proof}

\begin{remark}[What framed injectivity would imply]
Write $m=\min I$. In the range \eqref{range} the preceding
boundary calculation applies whenever $m+2k\ge q+3$.
At the lower bound $m+2k=q+2$,
the differential in the framed Weil algebra is instead
\[
 \dd(y_2y_Ic_2^{k-1})
 =y_Ic_2^k-y_2y_{I\setminus\{m\}}c_m c_2^{k-1}.
\]
The second term has polynomial weight $q$ and all terms from
larger indices are truncated. The differential preserves the
multiset of indices of all letters. In this multiset the only
possible source of a boundary with $|I|$ exterior letters
uses all $|I|+1$ distinct indices as exterior letters.
Thus the displayed difference spans the boundaries there,
and each term survives in cohomology. Distinct pairs $(I,k)$
give distinct multisets. In particular
$[y_3c_2^2]=[y_2c_3c_2]\ne0$ in $H^{13}(W_5)$.

In Fuks's notation $W_q$ denotes the Lie algebra of formal
vector fields. Its continuous cohomology is computed by our
truncated framed Weil algebra \cite[Theorem D.1]{BN}.
Pulling an unframed characteristic class back to the framed
space amounts to using $WO_q\hookrightarrow W_q$, as one
can take the metric connection making the frame parallel.
Hence the injectivity asserted in \cite[Theorem 5.7]{Fuks3}
would already imply universal nonvanishing for $m+2k=q+2$,
including the codimension-five example. It gives no such
conclusion for the kernel in Corollary~\ref{ker}.
The construction below is independent of that assertion.
\end{remark}

We first give the common transgression calculation. Section~\ref{torus}
then proves the negative answer in codimension ten. This test
uses neither the cocompact lattice nor the weighted circle action
in the proof of Theorem~\ref{main}. The weighted construction also gives
a pair of foliations with homotopic tangent distributions
distinguished by a secondary class.

For clarity, the characteristic map sends $c_j$ to the
corresponding polynomial in the curvature of an extension of
the Bott partial connection and $y_i$ to its Chern--Simons
transgression from a metric connection. Odd Chern polynomials
at the metric end vanish. At the Bott end each curvature
entry is in the ideal generated by the $q$ conormal forms,
so the polynomial truncation holds on the level of forms.
Rescaling each pair $(y_i,c_i)$ by the same nonzero constant
has no effect on a nonvanishing assertion.

\section{Transgression for a flat summand}\label{transgression}
Let $E$ be a flat real vector bundle with a parallel volume and
a compatible metric $H$. In a flat volume frame its matrix is
positive definite of determinant one. The connection $\dd+S$
with $S=H^{-1}\dd H/2$ preserves the metric since
$S^tH+HS=\dd H$. Put
\[
 \tau_j=\tr((H^{-1}\dd H)^{2j-1}),\qquad
 h_j=-\frac{1}{2^{2j-1}}\int_0^1(t^2-2t)^{j-1}\,\dd t
\]
for odd $j$. For any invariant polynomial $P$, write
$TP(D^0,D^1)$ for the transgression along the segment from
$D^0$ to $D^1$, with derivative $P(F^1)-P(F^0)$.
Then
\begin{equation}\label{flat}
 Tc_j(\dd+S,\dd)=h_j\tau_j.
\end{equation}
Indeed, the curvature of $\dd+tS$ is $(t^2-2t)S^2$.
All positive traces of its powers vanish by graded cyclicity.
Newton's identities therefore reduce the first derivative
of $c_j$ at this curvature to $1/j$ times that of $s_j$
for odd $j$. Reversing the path gives \eqref{flat}.
For even $j$ the analogous integrand is proportional to
$\tr(S^{2j-1})=0$. At each point choose a constant frame with $H=I$ there, so
$S$ is symmetric at the point. Reversing the order in a trace of
symmetric one-forms of length $3$ modulo $4$ changes sign.
For odd $j$, the change $t=2s$ and symmetry about $s=1/2$
give $h_j=-((j-1)!)^2/(2(2j-1)!)$. In particular
$h_3=-1/60$, $h_5=-1/1260$ and $\tau_1=0$.

We record the effect of adjoining an oriented real plane $W$.
Suppose the two connections on $W\oplus E$ have matrices
\[
  D^0=D_W\oplus(\dd+S),\qquad
  D^1=\begin{pmatrix}D_W&\beta\\0&\dd\end{pmatrix}
\]
in the indicated splitting, with $D_W$ metric. The interpolation
on the product with the parameter interval has zero parameter
component. In particular its curvature is
\[
 \widetilde F=\begin{pmatrix}
 F_W& *\\
 0&\big((1-\lambda)^2-2(1-\lambda)\big)S^2-\dd\lambda\wedge S
 \end{pmatrix}.
\]
The term marked by a star includes $\dd\lambda\wedge\beta$.
Even forms commute, so the determinant of $I+\zeta\widetilde F$
is the product of the two diagonal determinants. The plane
contributes $1+\zeta^2 c_2(F_W)$, independently of $\lambda$.
Taking the interval coefficient and integrating gives, for
odd $i\ge3$ in the range of the flat summand,
\begin{align}
 c_2(F^1)&=c_2(F_W),\nonumber\\
 Tc_i(D^0,D^1)&=h_i\tau_i+c_2(F_W)h_{i-2}\tau_{i-2}.
 \label{block}
\end{align}
These representative forms are closed since the odd coefficients
vanish at both endpoints. Only evaluations on cocycles in
$WO_q$ will be taken as intrinsic characteristic classes.

\section{A torus test in codimension ten}\label{torus}
In the measured setting Hurder \cite[Example 4.6 and Lemma 4.7]{Measured}
uses a torus suspension, crediting Thurston, to pair odd forms
with a transverse volume. In that suspension the flat normal
connection is adapted, so all positive-weight curvature
polynomials vanish for this connection. Here a second, dual torus
and a Poincar\'e line produce the fiber volume from $c_2^4$ of
the normal bundle itself. The resulting ordinary secondary class
$y_5c_2^4$ vanishes for every normally framed foliation, since
it is exact in $W_{10}$ by Corollary~\ref{ker}.

By \cite[(1.1), Theorem 1.1(iv)]{Brown} with $g=7$ and $h=8$,
the degree-nine form $\tr((H^{-1}\dd H)^9)$ gives a nonzero
class on $\SL_8(\Z)$. Indeed $\omega^9$ is among the
generators of $\Omega_{nc}(7)$ since $2\cdot7-5=9$,
and (iv) maps this space injectively into ordinary cohomology
for every $h\ge7$. Passing from the positive cone to the
determinant-one slice loses no class, by equivariant radial
retraction. Using inverse transpose instead of the standard
action amounts to an automorphism of the integral group.
The class stays nonzero on a torsion-free
finite-index subgroup by transfer. Choose a smooth closed
oriented nine-manifold $B'$ mapped to the locally symmetric
quotient, with nonzero period, by the rational realization
theorem of Thom \cite[Theorem III.4]{Thom}. In detail, choose
a rational homology class with nonzero pairing, clear
denominators, represent the resulting class on a finite
subcomplex of a triangulation, realize a nonzero multiple
and smooth the map. Pull back the flat standard bundle and its
metric. Write $\tau_5$ for the resulting form.

Over $B'$ form the flat bundle $Z'$ with fiber
$T^8\times(T^8)^*$ and monodromy $(A,A^{-t})$.
Define the Poincar\'e line $L\to Z'$ by the transitions
\begin{align*}
 (x,y,z)&\longmapsto (x+\ell,y+m,e^{2\pi i m^t x}z),\\
 (x,y,z)&\longmapsto (Ax,A^{-t}y,z)
\end{align*}
for integral translations and the indicated monodromy.
Integrality of $m^t\ell$ and invariance of $m^t x$ under paired
linear substitutions verify the relations. The unitary
connection $\dd-2\pi i y^t\dd x$ has curvature
$2\pi i\,\omega$ with $\omega=\sum\dd x_j\wedge\dd y_j$.
Compactify each complex line to $\CP^1$. Local submersions
$(x,z)$, using $1/z$ at infinity, define a smooth foliation
$\F'$ of codimension ten on the compactification $M'$.
In particular the transition at infinity uses the inverse
phase. The line connection is parallel in these frames
along the plaques, on which $x$ is constant.
Its zero section $j:Z'\to M'$ is saturated. Over any connected
component of $B'$, the equations $x=0$ in the first torus and
$z=0$ give a compact leaf with fiber $(T^8)^*$.
Along it the normal partial connection is the direct sum of
the standard flat connection and the partial connection on
the line. The mixed derivative of the phase is multiplied by
$z$, hence vanishes there. These data suffice to compute the
restricted class. Here we restrict the ambient normal bundle
and its connection. The induced foliation of $Z'$ itself has
codimension eight.

For precision, put $Q'=TM'/T\F'$. On the finite chart use the
projection $p:L\to Z'$, which maps each plaque into a plaque of
the induced foliation. Identify $Q'$ there with $p^*j^*Q'$ by
parallel transport along radial segments for any auxiliary
connection. On $Z'$ the prescribed direct-sum connection minus
the restriction of any global Bott connection is an
$\operatorname{End}(j^*Q')$-valued one-form $\eta$ annihilating the
induced leaf directions. Add $\chi p^*\eta$ to the global
connection, using a smooth cutoff supported in the tube and
equal to one near the section. The added term still annihilates
$T\F'$ because $p$ maps leaf directions to leaf directions.
This realizes the prescribed restriction. For the reference
connection, extend the block metric $g_0$ by convex interpolation,
keeping the metric equal to $p^*g_0$ on a smaller tube. There
the difference on the section between the required reference
connection and a global metric connection pulls back to a
skew endomorphism-valued one-form. A cutoff in this smaller
tube therefore realizes the reference restriction as well.

Here $c_2(F_W)=(2\pi)^2\omega^2$ on the section, with the
underlying real plane of $L$ in the role of $W$. Apply
\eqref{block} with $\beta=0$ on the section. The term involving
$\tau_3$ contains $\omega^{10}$, which vanishes because
$\omega$ is entirely vertical in the flat charts and the torus
has dimension sixteen. The absolute fiber integral of
$\omega^8$ is $8!$. Consequently
\[
 \left|\int_{Z'}j^*\Delta_{\F'}(y_5c_2^4)\right|=
 \frac{(2\pi)^8\,8!}{1260}
 \left|\int_{B'}\tau_5\right|>0 .
\]
This is a numerical secondary period on a closed
$25$-dimensional cycle. The weight $5+8=13$ exceeds $11$,
so the class already lifts through $WO_{11}$. This check alone
refutes the general vanishing assertion.

\subsection*{The same test in larger ranks}
Replace $8$ by an even $r\ge8$ in the two torus factors and
use the degree-nine class for $\SL_r(\Z)$. Brown's theorem
applies with $g=7$ and $h=r$. In codimension $q=r+2$ the
class $y_5c_2^{r/2}$ lifts since $5+r>q+1$. The correction
contains $\omega^{r+2}=0$, and the absolute period on the
$(2r+9)$-dimensional section is
\[
 \frac{(2\pi)^r r!}{1260}\left|\int_{B'}\tau_5\right|.
\]
For sufficiently large even $r$ the only arithmetic input here
already follows from Borel's stable cohomology theorem
\cite[\S0.1, Theorem 7.5 and \S9.5(3)]{Borel}. For example,
$\SL_{48}$ has rational rank $47$. Borel's lower bound for
the stability range is $[47/4]'=11>9$, where $[x]'$ denotes
the largest integer strictly below $x$. The invariant nine-form
is nonzero by the cycle calculation in the next section.
This stable version gives a counterexample
in higher codimension without the unstable calculation.

\section{Flat bundles carrying odd forms}
The flat-bundle ingredient is classical, see for instance
\cite[Theorem 4.17]{KT}. We give the formulas and lattice
details needed for compatibility with the circle bundle.

Let $a=2^{1/4}$, $K=\Q(\sqrt2)$ and $L=K(a)$, with
$\overline a=-a$. Use the order $\mathcal O=\Z[a]$ and the
Hermitian form $h(v,w)=\sum v_j\overline{w_j}$ on $L^n$.
The real vector space $V=L^n\otimes_{\Q}\R$ has coordinates
\[
 v=(x,y,w)\in\R^n\oplus\R^n\oplus\C^n
\]
from the embeddings $a\mapsto a,-a,ia$. Here and below $i$ in
a complex scalar denotes the imaginary unit. The special unitary
group of $h$ at the two real places of $K$ is
$\SL_n(\R)\times\SU(n)$. An element $(A,U)$ acts on $V$ by
$(Ax,A^{-t}y,Uw)$. The superscript $-t$ denotes inverse transpose.

\begin{lemma}\label{lattice}
Let $J=\SL_n(\R)\times\SU(n)$ and $\Lambda=\mathcal O^n$.
Set $\Gamma_0=\{g\in J:g\Lambda=\Lambda,\;
 (g-I)\Lambda\subseteq3\Lambda\}$. The first projection
identifies $\Gamma_0$ with a torsion-free cocompact lattice
$\Gamma<\SL_n(\R)$. We let $\Gamma$ act on $V$ via this
identification with $\Gamma_0$.
\end{lemma}
\begin{proof}
For $0\ne v\in\Lambda$ the element
$h(v,v)$ is in $\Z[\sqrt2]$ and is nonzero since its second
real embedding is positive. Extend $h$ over $\R$ and write $gv=(x',y',w')$. Its two
real diagonal components are $(x')^t y'$ and $\|w'\|^2$.
Invariance of $h$ gives the bound
\[
 1\le |N_{K/\Q}(h(v,v))|=|(x')^t y'|\,\|w'\|^2\le\|gv\|^4 .
\]
Thus $g\Lambda$ has a uniform positive lower bound
on lengths of nonzero vectors and a fixed covolume. The
covolume is constant since the real determinant of the
displayed representation is one. By Mahler's criterion
\cite[Theorem 7.16]{Boutonnet} the orbit is relatively
compact in the space of lattices.

For clarity, $J$ is the common stabilizer of finitely many
rational tensors on the underlying rational vector space.
Use multiplication by $a$, the rational components of $h$
and the rational components of the $L$-valued determinant.
Commutation with $a$ enforces linearity over $L\otimes\R$.
Clear denominators in these tensors. If $g_m\in J$, pass to a
subsequence such that $g_m D_m$ converges in the real special
linear group, with $D_m\in\SL(\Lambda)$. Indeed one first obtains
converging bases after integral basis changes. Pass to a
subsequence with common determinant sign and, if necessary,
multiply all changes on the right by a fixed integral
reflection. The tensors transformed
by $(g_mD_m)^{-1}$ are integral and bounded, hence constant on
a further subsequence. For each of the tensors $T$ we have
$D_m^{-1}\cdot T=D_1^{-1}\cdot T$ on this subsequence,
relabelled from one. Thus $\gamma_m=D_mD_1^{-1}$ lies in
$J\cap\SL(\Lambda)$ and $g_m\gamma_m$ converges in the closed
group $J$. This proves compactness modulo the integral
stabilizer, as in \cite[proof of Proposition 7.15]{Boutonnet}.

Every integral stabilizer element commutes with multiplication
by $a$ on $\Lambda\otimes\Q=L^n$, so is represented by a matrix
over $L$. Its first real embedding determines that matrix.
Thus projection to the first factor is injective. The projection is
discrete by compactness of the second factor and cocompact by
surjectivity on the ambient group. Intersecting the integral
group with the principal congruence subgroup of level three
gives a finite-index subgroup, the kernel of the action on
$\Lambda/3\Lambda$, so cocompactness is preserved. This subgroup
is torsion-free. Indeed, for an element $I+3^rD$ of prime order,
$r\ge1$ and $D$ nonzero modulo three, the binomial expansion
contradicts the order equation modulo $3^{r+1}$ for primes
other than three and modulo $3^{r+2}$ for three.
\end{proof}

Set $X=\SL_n(\R)/\SO(n)$ and $B=\G\backslash X$. This is a
closed oriented manifold. Indeed stabilizers are discrete
subgroups of compact groups, hence finite and here trivial.
The ambient connected Lie group preserves orientation.
Regard $X$ as the space of positive
definite matrices $H$ of determinant one with
$H\mapsto A^{-t}HA^{-1}$. On the flat standard bundle $E$ over
$B$ take the metric $H$ and use the notation of
Section~\ref{transgression}.

For $3\le j\le n$ odd, $\tau_j$ is nonzero. At the identity
use the $j-1$ diagonal matrices $E_{ss}-E_{jj}$,
$1\le s<j$, followed by the $j$ symmetric edge matrices
$E_{s,s+1}+E_{s+1,s}$ of a cycle on $j$ vertices, with
$j+1=1$ in the last edge. In the alternating trace, a nonzero
term traverses the cycle in one of two directions. Two
consecutive diagonal letters cancel under alternation, so there
is one loop at each vertex except one. Starting with vertex
$j$ empty, moving the loop at $s$ to $j$ changes both the
diagonal sign and the permutation sign. In fact the letter
crosses an odd number of positions, consisting of the edges
of a path to $j$ and one loop for each interior vertex of
the path. If two loops occur at one vertex, their two orders
cancel in pairs. Thus there are $j$ choices of empty vertex.
Cyclic shifts preserve
the sign, as does reversal since $2j-1\equiv1\bmod4$.
Each choice has two directions and $2j-1$ cyclic shifts,
so the absolute value is $2j(2j-1)$. Both $\tau_j$ and its Hodge
dual for an invariant metric descend to closed forms on $B$.
Indeed, all invariant forms on the symmetric space are closed,
as the bracket of two symmetric tangent matrices is skew.
In particular $\int_B\tau_j\wedge *\tau_j>0$.

For products, write $\tau_I=\bigwedge_{j\in I}\tau_j$ in
increasing order. These invariant forms are linearly independent.
Indeed, for the largest odd $g\le n$, restrict to the upper
$g$-block with complementary identity. The product
$\tau_3\wedge\tau_5\wedge\cdots\wedge\tau_g$ is a nonzero
volume form on the determinant-one positive cone of size $g$.
We include a proof to specify exactly which trace forms occur.

At the identity let $P$ be the space of trace-free symmetric
$g\times g$ matrices and let $A$ be the tautological
matrix-valued one-form on $P$. The volume tensor on $P$ is
$\mathrm{O}(g)$-invariant, since $\SO(g)$ is connected and,
for odd $g$, the other component contains $-I$, acting trivially.
Precompose in each argument with the equivariant projection
$\R^g\otimes\R^g\to P$ given by symmetrization and removal
of the trace. By the first fundamental theorem for the orthogonal
group \cite[Theorem 4.1]{LZ}, the resulting multilinear form is
a linear combination of pairwise contractions. Restrict back
to $P$ and alternate. Each matrix has two indices, so the
contraction graph is a union of cycles, allowing loops and
double edges. A cycle gives a trace of a word in the symmetric
matrices. Alternation thus yields a linear combination of
products of $\tr(A^j)$.

Even powers have zero trace by graded cyclicity. Transposition
kills lengths $3$ modulo $4$, and $\tr A=0$. Moreover $A^2$ is
a matrix over the commutative even exterior algebra. Its power
traces all vanish, so Newton's identities and Cayley--Hamilton
give $A^{2g}=0$. The only remaining lengths are $5,9,\ldots,2g-1$.
Each occurs at most once in a nonzero product, and their sum is
$g(g+1)/2-1=\dim P$. The volume tensor is nonzero, so the full
product must be nonzero. These are precisely the values of the
specified trace forms at the identity.
Multiplication
by the complementary product isolates any given monomial
in a relation of fixed degree. Thus a nontrivial linear
combination of a fixed degree is a nonzero invariant form.
The argument with the Hodge dual applies unchanged.
The single-generator examples need only the elementary cycle
calculation above.

\section{A circle bundle with a partial flat connection}\label{circle}
Write the $K$-valued alternating form
\[
 P(v,v')=\frac{h(v,v')-h(v',v)}{2a}
           =\Phi(v,v')+\sqrt2\,\Psi(v,v').
\]
Here $\Phi,\Psi$ are rational forms extended to $V$.
For $v=b+ac$, $v'=d+ae$ in $\Lambda$ one gets
$P(v,v')=c^td-b^te$ in $\Z[\sqrt2]$. Thus $\Phi$ and
$\Psi$ take integral values on the lattice. Both are
$\Gamma$-invariant. Under the two embeddings of $K$ they give
constant differential forms
\[
 \Omega_+=\Phi+\sqrt2\Psi=\frac{1}{2a}\sum_j\dd x_j\wedge\dd y_j,
 \qquad
 \Omega_-=\Phi-\sqrt2\Psi .
\]
The second is symplectic on the complex summand and zero on
the first two summands. In particular
$\Omega_\pm^{n+1}=0$ and $\Omega_+^n\Omega_-^n$ is a volume
form on $V$. Products of differential forms denote exterior
products.

On $X\times V\times\R_s\times\C_z$ let $\Gamma$ act on
$X,V$ as before and trivially on $s,z$. Include the transformations
\begin{equation}\label{translations}
 (v,s,z)\longmapsto
 (v+\lambda,\ s+m+\Psi(\lambda,v),\
                   e^{2\pi i\Phi(\lambda,v)}z),
 \qquad \lambda\in\Lambda,\quad m\in\Z .
\end{equation}
The extra central shift in a composition is integral and the
extra complex phase is one. The lattice action preserves these
relations. Forgetting $z$ gives a free properly discontinuous
action, as is seen successively on $X$, $V$ and $\R$.
The resulting base $Z$ is a bundle over $B$ with compact
$(4n+1)$-dimensional fiber, a circle bundle over $V/\Lambda$.
The coordinate $z$ defines a Hermitian line bundle $L_0$ on $Z$.
The fiber orientation given by the ordered real summands of
$V$ and the central line is preserved by all changes of chart.

Define
\[
 \theta=\dd s-\Psi(v,\dd v),\qquad
 A_0=-\Phi(v,\dd v)+\sqrt2\,\theta
     =\sqrt2\,\dd s-\Omega_+(v,\dd v).
\]
The first form descends and
$\dd\theta=-(\Omega_+-\Omega_-)/\sqrt2$.
The second changes by $-\Phi(\lambda,\dd v)$ in
\eqref{translations}. Hence $\dd+2\pi i A_0$ is a unitary
connection on $L_0$ with curvature $-4\pi i\Omega_+$.
Using $c_1=[iF/(2\pi)]$ for a unitary line, we have
$u=c_1(L_0)=2[\Omega_+]$ and $u^{n+1}=0$.

Let $\HH$ be the foliation of $Z$ with local submersions $x$.
The changes in $x$ are affine with linear part $A$, so its
normal bundle with its partial connection is the pullback of
$E$ with the restriction of its flat connection. Throughout,
pullbacks by evident projections are left implicit. The
connection on $L_0$ is flat along $\HH$, since $\Omega_+$
vanishes on pairs tangent to $\HH$. Concretely, putting
\[
 f=\sqrt2\,s-\frac{x^t y}{2a},\qquad z'=e^{2\pi i f}z
\]
changes the real connection form to $a^{-1}y^t\dd x$.
The exponent divided by $2\pi i$ in the new transition for
$z'$ is
$\sqrt2 m-a^{-1}x^t\lambda_y-(2a)^{-1}\lambda_x^t\lambda_y$
for the indicated lifts. Its variable part depends only on $x$.

We will use the following detection property. If $\rho$ is
a nonzero invariant form on $B$ and $0\le d\le n$, then
\begin{equation}\label{detect}
 [\rho]u^d\ne0 \quad\text{on }Z .
\end{equation}
Indeed, the form
\[
 \Xi_d=\Omega_+^{n-d}\theta
              \sum_{j=0}^n\Omega_+^j\Omega_-^{n-j}
\]
is closed by the difference-of-powers identity, and
$\Omega_+^d\Xi_d=\theta\Omega_+^n\Omega_-^n$ is a volume
form on each fiber. All these forms descend without any base
correction by invariance. Pairing with $(*\rho)\Xi_d$ gives a
nonzero multiple of $\int_B\rho\wedge *\rho$. If one tests
$[\rho']u^{d'}$ of the same total degree with this fixed
complement, terms with $d'<d$ vanish by excess base degree.
For $d'>d$ the power of $\Omega_+$ in every term exceeds $n$.
These are statements about the specified forms.

\section{One extra power from a weighted circle action}
Choose $N\ge n+1$. Let $L_{\rm pr}$ be a Hermitian line on $\CP^N$
with $t=c_1(L_{\rm pr})$ a generator. Over $Z\times\CP^N$ put
\[
 \mathcal V=(L_0\otimes L_{\rm pr})\oplus L_{\rm pr}^{\otimes2},\qquad
 \pi:M=S(\mathcal V)\longrightarrow Z\times\CP^N .
\]
On each sphere take the line field of the locally free action
\[
 (z_1,z_2)\longmapsto(e^{i\varphi}z_1,e^{2i\varphi}z_2).
\]
In local frames of $L_0$ parallel along $\HH$ and arbitrary
unitary frames of $L_{\rm pr}$, add the directions of $\HH$ and all
directions of $\CP^N$ to this line field. A change of frame
of $L_{\rm pr}$ moves the sphere along the displayed circle, and a
change of the parallel frame of $L_0$ is constant along each
plaque. The distribution is therefore well defined.
In each chart it is a product of integrable distributions.
The circle generator never vanishes, including where the
stabilizer has order two. This gives a regular foliation $\F$
on the closed manifold $M$, of codimension $n+2$. The sphere
fibers carry the boundary orientation from the complex bundle,
and the base is oriented, so $M$ is oriented.

Let $Q$ be its normal bundle and $W$ the vertical tangent
bundle of the sphere modulo the oriented orbit line. There is
an exact sequence of bundles with leafwise partial connections
\begin{equation}\label{flag}
 0\longrightarrow W\longrightarrow Q\longrightarrow E
 \longrightarrow0 .
\end{equation}
This follows in the displayed product charts by differentiating
the transverse maps, whose first component depends only on
$x$. The round metric on the spheres induces a holonomy
invariant metric on $W$. Indeed the circle flow and the
transition rotations preserve the metric and the orbit line.
The quotient $E$ has parallel determinant. These give the
invariant transverse volume. There is no need for a
leafwise parallel splitting of \eqref{flag}.

No leaf is compact. In fact a leaf is dense in the level of
$|z_1|^2$ containing it. To see the global assertion, pull
back to $X\times V\times\R\times\CP^N$. Trivialize $L_0$
there by the parallel coordinate $z'$. The lifted leaves are
the fibers of the map to $\R^n\times(S^3/S^1)$ given by
$x$ and the weighted orbit. The orbit is independent of the
choice of frame of $L_{\rm pr}$. The fibers are connected since they
are circle bundles over a connected product with $x$ fixed.
The map is open in product charts. Downstairs the preimage
of a leaf is the union of the translates of a lifted leaf.
The $\Lambda$-translations of $x$ are dense since their
projection contains $(\Z+a\Z)^n$. After each such translation
the central shifts still give all powers of
$e^{2\pi i\sqrt2}$ on the first parallel sphere coordinate.
Together with the weighted orbit they give dense phases at
each interior level. At either endpoint there is a single
weighted orbit at that level. Openness now proves density.
Each level has dimension strictly greater than the leaf
dimension, so a compact leaf is impossible.

Choose a smooth splitting and a triangular Bott connection
preserving $W$, with diagonal entries a metric Bott connection
$D_W$ and the flat connection on $E$. Such a choice extends
the partial connection by extending its off-diagonal entry
as a one-form. Use $D_W\oplus(\dd+S)$ as reference for the direct-sum
metric. Thus Section~\ref{transgression} applies without a
leafwise splitting. Put $p=p_1(W)$. In \eqref{block} we have
$[c_2(F_W)]=(2\pi)^2p$ and the forms $\tau_i$ are pulled back
from $B$.

Adding the radial and orbit lines to $W$ gives
$\pi^*\mathcal V_{\R}$. Hence
\[
 p=(u+t)^2+4t^2,\qquad 2t(u+t)=0.
\]
The second equation follows from the Euler class of
$\mathcal V_{\R}$. More precisely the Gysin sequence identifies
the image of $\pi^*$, as a ring, with
\[
 H^*(Z)[t]/(t^{N+1},\,t^2+ut)=H^*(Z)\oplus tH^*(Z).
\]
The equality on the right is a module decomposition since
the relation is monic and $u^{n+1}=0$ makes $t^{N+1}$ redundant.
In particular the representative of degree at most one in
$t$ is unique, even over this coefficient ring with zero
divisors. For $N=n$, the relation $t^{n+1}=0$ would force
$u^n t=0$.
In this ring
\begin{equation}\label{power}
 p=u^2-3ut,\qquad
 p^k=u^{2k}+(1-4^k)u^{2k-1}t\quad (k\ge1).
\end{equation}

\begin{proof}[Proof of Theorem \ref{main}]
Take a putative nonzero relation in a single total degree.
Let $D$ be the greatest value of $\sum_{i\in I}(2i-1)$
with nonzero coefficient. At this value $k$ is fixed.
In the product of \eqref{block} the terms of base degree $D$
come only from the first summands and give a nonzero
invariant linear combination $\rho$ of the $\tau_I$, times
$p^k$. All constant factors have been absorbed into $\rho$.
The correction terms have strictly smaller base degree.
In the Gysin module take the coefficient of $t$ and pair
on $Z$ with $(*\rho)\Xi_{2k-1}$. The leading term survives
by \eqref{power} and \eqref{detect}, since $1-4^k\ne0$
and $2k-1\le n$. Each term with lower base degree $D'<D$
has the form $[\rho']p^{k'}$ with
$k'=k+(D-D')/4>k$. After extraction of the $t$ coefficient,
multiplication by $\Xi_{2k-1}$ produces only powers of
$\Omega_+$ of exponent $n+2(k'-k)+j>n$, $j\ge0$. Every
such term vanishes as a form. This contradicts the relation.
\end{proof}

For $q=5$ take $n=3$ and $N=4$. Then
$\dim B=5$, $\dim Z=18$ and $\dim M=29$.
The class in question has the explicit value
\[
 \Delta_{\F}(y_3 c_2^2)
 =-\frac{(2\pi)^4}{60}[\tau_3]p^2
 =\frac{(2\pi)^4}{4}[\tau_3]u^3t\ne0.
\]
The term $u^3t$ is essential. Equal circle weights would give
zero here.

For $n\ge5$ a useful check dispenses with the projective space
and the unequal weights. Take $S(L_0\oplus\C)$ over $Z$ with
the ordinary Hopf action. The horizontal directions of
$\HH$ and the orbit line again define a foliation with
\eqref{flag}, this time with neither a projective factor nor
a twist from it. The Euler class of the sum vanishes,
so the pullback is injective, and $p=u^2$. With $i=5$ and
$2k$ the largest even number at most $n$, the leading term
is detected by \eqref{detect}. The correction contains
$u^{2k+2}=0$. This gives the negative answer in every
codimension at least seven using only one generator.

\subsection*{A direct period in codimension five}
Starting again from \eqref{block}, one can bypass the Gysin
ring computation by pairing on the entire $29$-manifold. Use the convention
$c_1=[iF/(2\pi)]$ for a complex line, put
$U=2\Omega_+$ and choose a curvature representative $T_0$
of $t$ on $\CP^4$ with $\int_{\CP^4}T_0^4=1$.
Then $U^4=T_0^5=0$ as forms. Choose a normalized angular
three-form $\psi$ on the sphere bundle with
\[
  \pi_!\psi=1,\qquad
  \dd\psi=-2T_0(U+T_0).
\]
Indeed the direct-sum connection gives the indicated Euler
form. One construction takes a closed Thom form supported
away from the boundary of the disk bundle. Subtract the
pullback of the Euler form to obtain an exact form on the
disk bundle, then restrict a primitive to the boundary.
Stokes' theorem on the disks gives the fiber normalization.

Consider the degree-sixteen form
\[
  \mathcal D_{16}=\Xi_3\,\psi\,
   (T_0^3-U T_0^2+U^2 T_0-U^3).
\]
It is closed since its derivative contains the factor
$T_0(T_0^4-U^4)=0$. In the product of the parenthesis with
$\big((U+T_0)^2+4T_0^2\big)^2$, the coefficient of $T_0^4$
is $(4-14+20-25)U^3=-15U^3$. Integration over the sphere,
the projective space and the fibers of $Z\to B$ gives
\[
 \left|\int_M \Delta_{\F}(y_3 c_2^2)\,\mathcal D_{16}\right|
 = \frac{(2\pi)^4}{4}
 \left|\int_B\tau_3\right|
 \left|\int_{Z_b} U^3\Xi_3\right|>0 ,
\]
where $Z_b$ is any fiber and we use any closed representative
of the secondary class. The first integral on the right is
nonzero because $\tau_3$ is an invariant volume form in
dimension five. The second can be evaluated in the lattice basis. Write
$v=b+ac$, where $b=b_0+\sqrt2\,b_1$ and $c=c_0+\sqrt2\,c_1$.
Then
\[
 \Omega_\pm=\sum_j\dd(c_{0,j}\pm\sqrt2\,c_{1,j})
               \wedge\dd(b_{0,j}\pm\sqrt2\,b_{1,j}).
\]
The two changes of coordinates have combined absolute
determinant $8$ per index, and the central circle has
$\int\theta=1$. Thus for $U=2\Omega_+$ in general rank,
\[
 \left|\int_{Z_b}U^n\Xi_n\right|=16^n(n!)^2.
\]
At $n=3$ this is $147456$, so the absolute period above is
$36864(2\pi)^4|\int_B\tau_3|$.

\section{Consequences and limits}
\subsection*{Primary classes and vanishing hypotheses}
For every $n\ge3$ the weighted construction gives
\[
  p_1(Q)^k\ne0 \qquad(1\le 2k\le n+1)
\]
by \eqref{power} and \eqref{detect} with $\rho=1$. In particular
$p_1(Q)^2=-15u^3t\ne0$ for $q=5$. The primary nonvanishing
alone also follows from products of $k$ copies of Morita's
codimension-two example \cite[\S3, p.~257]{Morita77},
discussed in \cite[pp.~10--11]{Diff}. On the product
the top power is $k!$ times the product of the first Pontryagin
classes. To raise codimension by $q-2k$ one may take the product
with the point foliation of a torus of that dimension.
The rank-five Haefliger structure over $\CP^4$ in
\cite[\S2]{Kuosa} has Pontryagin numbers $(p_1^2,p_2)=(1,0)$.
Here the regular foliation on a closed manifold detects the
secondary product together with the primary power.
The largest even $2k\le n+1$ always gives $4k>q$ for $n\ge3$.
In particular neither $Q$ nor $W$ admits a connection whose
curvature $F$ satisfies $\iota_X F=0$ for every $X\in T\F$.
Indeed all characteristic forms of such a connection in
degrees above $q$ would vanish by horizontal degree.
The holonomy-invariant metric on $W$ only requires metricity
of its partial connection.

In Lazarov's vanishing theorem \cite[pp.~89--90, Theorem 2]{Laz}
the starting foliation has a flat basic connection on its
normal bundle. The commuting transverse linear fields
adjoined to it are pointwise independent modulo the original
leaf directions.
The original normal bundle is therefore an extension of the
resulting normal bundle by the trivial bundle spanned by the
projected fields. All positive real Pontryagin
classes of the resulting normal bundle therefore vanish.
This excludes such a presentation here. In particular the
flat quotient in \eqref{flag} alone is insufficient for
Lazarov's hypothesis.

\subsection*{A pair with homotopic tangent distributions}
In the notation of \cite[Problems 1.1 and 1.2]{Rigid} one can
distinguish smooth path components without choosing normal
framings. On the very same $M$, let $\F_+$ be the foliation
above and form $\F_-$ by using the $y$-coordinates in place
of $x$. The curvature $\Omega_+$ also vanishes on pairs in
$\ker\dd y$. Consequently the same connection defines the
second lift. In the parallel gauge one now uses
$f_-=\sqrt2\,s+x^t y/(2a)$. The real connection form becomes
$-x^t\dd y/a$, and the variable part of the transition phase
depends only on $y$. Its flat quotient is now $E^*$ with metric
$H^{-1}$. In flat frames,
\[
 (H^{-1})^{-1}\dd H^{-1}=-H(H^{-1}\dd H)H^{-1}.
\]
Thus every $\tau_i$ changes sign, while $p$ is unchanged.
Every detected single-generator class has opposite, nonzero
values on the pair.

For the plane-field homotopy use the same horizontal lift
in the sphere bundle for both endpoints, with the given line
connection and any unitary connection on $L_{\rm pr}$. Changes from
the latter contribute only the orbit direction. Include that
line and the projective base directions throughout. For the
remaining directions use the horizontal lift of the kernels
of the surjections
\[
  \cos(\varphi)\,\dd x+\sin(\varphi)\,H^{-1}\dd y:TZ\longrightarrow E,
  \qquad 0\le \varphi\le \pi/2.
\]
The two differentials take values in $E$ and $E^*$ respectively
and are jointly surjective, so this is a homotopy through
subbundles. Given a smooth foliation path $\F_t$, take a smooth
reparametrization $\phi$ constant near each end. The
distribution $T\F_{\phi(t)}\oplus0$ on $M\times[0,1]$ is
smooth and involutive since brackets are computed within
each slice. It defines a codimension-$(q+1)$ foliation. In the two
collars this is the product of the corresponding endpoint
foliation with the point foliation of an interval. By the
stabilization identity, the restrictions of the lifted class
are the endpoint classes. Since the inclusions are homotopic,
these classes would agree, contradicting the sign change.
This distinguishes smooth path components for $q=5$ and
$q\ge7$. For earlier examples see \cite[\S5]{Rigid}.

The open-manifold question following \cite[Problem 12.4]{Hurder}
motivates a comparison with fixed normal bundle type.
Pull both foliations back by $M\times\R\to M$. The tangent
distributions remain homotopic and hence the normal bundles
are isomorphic. The opposite nonzero secondary classes survive
by restriction to the zero slice, so there is still no smooth
path of foliations between the two. A nullhomotopic classifying
map would already be excluded by $p_1(Q)\ne0$. The distinction
between the two pullbacks uses secondary classes.

\subsection*{Remaining cases}
The examples disprove the universal vanishing assertion.
They do not determine the full kernel of the characteristic
map. The polynomial weights in Theorem~\ref{main} are strictly
below $q$. The argument therefore leaves the residual case,
of polynomial weight exactly $q$, undecided. When $q=6$ one
has $n=4$ and \eqref{range} requires $5\le 2k\le5$.
For $q=3,4$ the construction has no flat odd generator
of the required rank. These are limitations of the examples,
not vanishing theorems.

\par
\end{document}